\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Prescribing mixing times on one expander},pdfauthor={Mack Grenfell},pdfsubject={Schreier graphs, anisotropic walks and mixing times},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\eps}{\varepsilon}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newtheorem{corollary}[theorem]{Corollary}

\usepackage{booktabs}
\newcommand{\T}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\1}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}

\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{21}{25}\selectfont\bfseries Prescribing mixing times on one expander\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 30 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Fix a nonuniform reversible walk on a coloured tree of degree at
least three. On one finite graph, with this walk's nonconstant
spectral radius asymptotic to the tree value, choose polynomially
many vertices with identical coloured tree balls of logarithmic
radius. At each vertex the mixing times in any prescribed finite
list of distinct $L^r$ norms, $1<r<2$, can be assigned independently
to bounded error throughout a box of side proportional to $\log N$.
All the profiles from two to infinity agree to polynomial relative
accuracy. We prove a stability estimate for changing one edge pair,
a decoupling estimate for different exponents, and an interval
theorem for the possible worst-start constants under arbitrary
additional spectral tests. The upper endpoint has a variational
formula in terms of finite killed walks. For nonuniform weights on two inverse pairs of
colours the sharp observation radius at $r=2-(\log N)^{-a}$ is
of order $(\log N)^{1-a}$ for each $0<a<1/5$ under a spectral
excess of order $(\log N)^{-2}$.\par
\endgroup

\section{The range of the times}

Fix $d\ge3$ and an involution $j\mapsto j^*$ of $[d]$.
A coloured graph has one outgoing edge of each colour at every
vertex, with the reverse edge of colour $j^*$. For
$p\in\cP=\{p>0:\sum_j p_j=1,\ p_j=p_{j^*}\}$ the walk
$P(p)=\sum_j p_j S_j$ is symmetric, where $S_j$ moves along colour
$j$. All finite graphs in the conclusions are simple and connected.
Write $\rho(p)$ for the operator norm on the infinite coloured tree,
$N$ for finite order, $L=\log N$ and $\Pi$ for uniform averaging.
The promise $R(p)$ means $\|P(p)-\Pi\|_{2\to2}\to\rho(p)$.
It controls both signs, without a specified rate.

Use counting norms for rows, $\alpha_r=1-1/r$ and
\[
 D_{p,r}(x,t)=N^{\alpha_r}\|P(p)^t(x,\cdot)-\Pi(x,\cdot)\|_r .
\]
Write $t_{p,r,x}(\eps)$ for the first integer time with
$D_{p,r}(x,t)\le\eps$ and $t_{p,r}(\eps)$ for the maximum over starts.
Except in profile comparisons the indices lie strictly between one
and two. For $1\le r\le2$ define $b_r>0$, $0<F_j<1$ by
\begin{equation}\label{param}
 p_j=b_r\frac{F_j}{1-F_j^2},\qquad
 \sum_j\frac{F_j^r}{1+F_j^r}=1 .
\end{equation}
For $1<r<2$ put
\[
 \lambda_r=b_r+\sum_jp_jF_j,\qquad
 A_r(p)=\frac{\alpha_r}{-\log\lambda_r}.
\]
The tree forces a lower bound $(A_r(p)-o(1))L$ at every start.
For a concrete instance of the main result take three self-inverse
colours with probabilities $(1/2,1/3,1/6)$ and exponents $4/3,5/3$.

\begin{theorem}[Independent prescriptions]\label{main}
Fix a nonuniform $p\in\cP$ and distinct $r_1,\ldots,r_k\in(1,2)$.
There exist $c,\eta,\sigma>0$ and deterministic numbers
$\tau_i(N)=A_{r_i}(p)L+o(L)$ with the following property.
At every sufficiently large even $N$, for \emph{any} array
\[
 m_{xi}\in[\tau_i(N),\,(A_{r_i}(p)+\eta)L]\cap\mathbb Z,\qquad
 1\le x\le\lfloor N^\sigma\rfloor,\quad 1\le i\le k ,
\]
one can choose graphs satisfying $R(p)$ with that many distinguished starts
such that
\[
 t_{p,r_i,x}(\eps)=m_{xi}+O_\eps(1)
\]
simultaneously, for every fixed $\eps>0$. The starts all have the
coloured tree ball of radius $\lfloor cL\rfloor$. For every fixed
$C_0<\infty$ and some $a>0$, uniformly for these starts,
$2\le u\le\infty$ and $0\le t\le C_0L$,
\begin{equation}\label{profiles}
 D_{p,u}(x,t)=N^{1-1/u}\|P_{\rm tree}(p)^t(o,\cdot)\|_u
                     (1+O(N^{-a})).
\end{equation}
All error estimates are uniform over the arrays.
\end{theorem}

In particular a single graph realizes a bounded-step net of an
entire $k$-dimensional box, by listing its integer points as rows
of the array. One may use the explicit lower endpoint
$(A_{r_i}(p)+\eta/2)L$ instead of $\tau_i(N)$, or approach the
tree constant in the limit. There is no assertion of independent
choices at a continuum of exponents. The box can be very narrow
when the exponents nearly coincide.

Write $w(p)$ for the list in \eqref{param} at two. The auxiliary
weight $a=\T_r(p)$ is specified by $w_j(a)=F_j^{r/2}$, using
\eqref{param} at $r$ for $p$. Equivalently normalize the list
$F_j^{r/2}/(1-F_j^r)$ to have sum one. We prove the following
more general version. All closures are relative to $\cP$.

\begin{theorem}[Several walks and spectral constraints]\label{several}
Let $S\subset\cP$ and take finitely many pairs $(p_i,r_i)$,
$p_i\in S$, $1<r_i<2$. Suppose the $a_i=\T_{r_i}(p_i)$
are pairwise distinct and outside $\overline S$.
Theorem~\ref{main} holds with each time and constant computed
at its own pair and with $R(q)$ for all $q\in S$.
Equation \eqref{profiles} holds at every fixed $q\in S$.
In a separate realization one can prescribe the vector of
\emph{worst-start} times to bounded error in a box of the same form.
If $a_i\in\overline S$ the $i$th leading time is forced to be
$A_{r_i}(p_i)$ at every start.
\end{theorem}

Section~\ref{predict} gives a predictor from a short initial walk
when a sparse set of rows has changed. The interval theorem, in
Section~\ref{interval}, characterizes the
attainable scalar worst-start limits under $R(S)$ as a closed
interval and expresses its upper endpoint using finite
partial graphs. We use $R(S)$ to mean $R(q)$ for every $q\in S$.
Section~\ref{moving} bounds the width of this interval and gives
matching observation radii in a range of exponents approaching two.

\topic{Where the proof turns}
The infinite tree gives two distinct exponential scales.
A walk returning to one vertex pays $\rho^t$.
The norm of a row cannot decrease appreciably faster than
$\lambda_r^t$, and $\rho<\lambda_r$. Hence repeated returns to a
small change have summable cost relative to the norm of the row.
This gives one-sided continuity at a specified start when a short
cycle is closed. We then separate different coordinates by making
the first contact with each of the other changes exponentially
unlikely in the appropriate weighted norm. Cutting paths at their
last visit to the start keeps that estimate valid in the presence
of the change intended for this coordinate.

\section{Two rates and the cost of a switch}

Fix $(p,r)$ with $1<r<2$, and abbreviate $P=P(p)$, $\rho=\rho(p)$,
$\lambda=\lambda_r$, $\alpha=1-1/r$, $r'=1/\alpha$, $A=A_r(p)$.
For a list $v$ write $v(z)$ for its product along a reduced word
$z$ (no adjacent inverse letters), with value one at the empty word.
We record details of the tree estimates to specify the normalization.

\topic{Energy}
The sum in \eqref{param} decreases strictly from $d/2$ to zero as
$b$ increases, since $0<F_j<1$ is determined by the first equation.
For $w=w(p)$ and every level $n\ge1$,
\begin{equation}\label{levels}
 \sum_{|z|=n} \frac{w(z)^2}{1+w_{\rm last}^2}=1,\qquad
 1\le\sum_{|z|=n} w(z)^2\le2 .
\end{equation}
Sum first over the allowed last letters. These identities apply
also with $w=F^{r/2}$. On any partial coloured graph put
\[
 E_w(f)=\sum_x f_x^2+
 \sum_{xy\ {\rm of\ colour}\ j}
 \frac{w_j^2(f_x^2+f_y^2)-2w_j f_xf_y}{1-w_j^2}.
\]
Count each undirected edge once. On a full graph $b_2 E_w$ is the
form of $(b_2+\sum_jp_j w_j)I-P$. On any rooted tree the energy is
\begin{equation}\label{energy}
 f_o^2+\sum_{x\to y}\frac{(f_y-w_j f_x)^2}{1-w_j^2},
\end{equation}
with tree edges oriented outwards. Quotients of nonnegative
symmetric kernels are bounded in modulus by testing on absolute
values. The test $w(z)$ through depth $m$, zero beyond, has bounded
energy and squared norm at least $m$ by \eqref{levels}. Hence
$\rho=b_2+\sum_jp_j w_j$. Projection of walks from the tree
increases every uncentered row norm and each return probability.
In particular $\|P-\Pi\|\ge\rho-o(1)$ on any finite sequence, by
first fixing an even return time then letting it increase. The
roots of the tree's even return probabilities converge to $\rho$.
Indeed, all diagonal entries coincide by transitivity and every
other entry is bounded by the diagonal by Cauchy--Schwarz. For a
finitely supported unit vector $f$ the even moment of order $2m$
is therefore bounded above by $\|f\|_1^2P^{2m}(o,o)$ and below
by $|\langle f,Pf\rangle|^{2m}$ by Jensen's inequality.

For variable $b$, differentiation gives
$(b+\sum p_j F_j)'=1-\sum F_j^2/(1+F_j^2)$.
At $b_1$ the expression being differentiated equals one because
$\sum_jp_j(1-F_j)=b_1$. Since $b_2<b_r<b_1$ we have
\begin{equation}\label{gaprates}
                   \rho<\lambda<1.
\end{equation}
For fixed nonuniform $p$ the map $r\mapsto\T_r(p)$ is injective
on $(1,2]$. If two indices give a common critical list $e^{-y_j}$,
then $p_i/p_j=\sinh(2y_j/r)/\sinh(2y_i/r)$ for both. For unequal
$y_i,y_j$ this is strictly monotone since $u\coth u$ increases on
positive arguments. Equal $y_j$ throughout would force uniformity.
Thus Theorem~\ref{several} includes Theorem~\ref{main}.

\begin{lemma}[Persistence]\label{persist}
On every full coloured graph, finite or infinite, and for every
nonnegative row $\mu$,
\[
 \|\mu P^m\|_r\ge c(m+1)^{-\alpha}\lambda^m\|\mu\|_r .
\]
On the tree $P^m(o,z)\le\lambda^m F(z)$.
\end{lemma}
\begin{proof}
The upper bound follows from $PF=\lambda F-b_r\1_o$ on the tree,
iterated from $F\ge\1_o$. For the other direction put
$G(z)=F(z)^{r-1}$ and $H=GC$ with
\[
 C(o)=1,\qquad C(zj)=F_j^{2-r}C(z)+B_j,\qquad
 B_j=\frac{1-F_j^2}{1+F_j^r}.
\]
Then $1\le C\le C_*$ by the recursion, since $F_j^{2-r}+B_j\ge1$.
The outward ratio satisfies
\begin{equation}\label{ratio}
 F_j\le H(zj)/H(z)\le(F_j+F_j^{r-1})/(1+F_j^r)<1 .
\end{equation}
We have $PH=\lambda H$ on the tree. Treating all letters as children
gives $(\lambda-b_r)H+b_rG$ by \eqref{param}. When the last letter
is $j$ the correction from using the parent is
$p_j[(F_j^{-1}-F_j)H-B_j(F_j^{-1}+F_j^{r-1})G]=b_r(H-G)$.
At the root no correction is needed. Now $\sum_{|z|\le m}H(z)^{r'}
\le C_*^{r'}(2m+1)$, so H\"older proves the lower bound for a tree
row. Project from each starting point and use
$(\sum a_i)^r\ge\sum a_i^r$ for nonnegative entries.
\end{proof}

Write $U_X(x,t)=\|X^t(x,\cdot)\|_r$ and $U_X(t)=\max_x U_X(x,t)$
for a finite walk $X$. In particular
\begin{equation}\label{persistback}
 U_X(x,t-s)\le C(s+1)^\alpha\lambda^{-s}U_X(x,t),\qquad
 N^{-\alpha}\le U_X(x,t)\quad(0\le s\le t).
\end{equation}
The same inequality holds for maxima. Always
$|D(x,t)-N^\alpha U_X(x,t)|\le1$. Thus $t_x(\eps)\ge A L-O_\eps(\log L)$.
If $\|X-\Pi\|\le\gamma<1$, interpolation gives
\begin{equation}\label{contract}
 \|X^s-\Pi\|_{r\to r}\le 2^{1-2\alpha}\gamma^{2\alpha s}.
\end{equation}
Consequently the times are $O_\eps(L)$ and changing a fixed
positive threshold costs boundedly many steps. An inequality
$U_X\le C U_Y$ at the crossing of $Y$ suffices for
$t_X(\eps)\le t_Y(\eps)+O_\eps(1)$, for a particular start or
for maxima.

\begin{lemma}[One switch]\label{switch}
Let $X,Y$ be walks with weights $p$ on the same vertex set,
differing only on rows of a set $B$ of bounded size. Suppose both
nonconstant norms are at most $\gamma<\lambda$. For $t\le C_0 L$
we have $U_X(t)\asymp U_Y(t)$.
If each pair of points of $B$ can be joined in $Y$ by a path of
bounded length, we also have $U_X(x,t)\le C U_Y(x,t)$ at every
start. The constants are uniform for fixed bounds.
\end{lemma}
\begin{proof}
Use
\[
 X^t-Y^t=\sum_{j<t}X^j(X-Y)Y^{t-j-1}.
\]
The row at $x$ in each summand costs at most
$2|B|(\gamma^j+1/N)U_Y(t-j-1)$. For the geometric part apply
\eqref{persistback} and sum $(j+2)^\alpha(\gamma/\lambda)^j$.
The other part is $O(L/N)=o(N^{-\alpha})$. Interchange $X,Y$.

For the rooted bound group paths hitting $B$ by first hit $a$ at
time $i$ and last hit $b$ at $i+j$. The part avoiding $B$ is
unchanged. The first-hit law is common, the middle costs at most
$X^j(a,b)\le\gamma^j+1/N$, and the last tail uses only unchanged
edges because the matrices are symmetric. For fixed $a,b,j$
replace the middle by a prescribed $Y$-path of length $l=l(a,b)$
and probability at least $c>0$ (allow $l=0$). Summing over $i$
costs at most the row $Y^{t-j+l}(x,\cdot)/c$ entrywise after
factoring out the middle bound. Indeed the different first-hit
times are disjoint at this common length. This holds also for a
zero-length tail. Contraction removes the extra $l$ steps and
\eqref{persistback} again sums the bound.
\end{proof}

\section{A spectral test for a row estimate}\label{operator}

We will need a quantitative estimate on infinite graphs and its
finite version with an arbitrarily small exponential loss.
Here $a=\T_r(p)$ and the norm promise is at $a$.

\begin{lemma}\label{block}
If $\|P(a)\|\le\rho(a)$ on a full infinite graph then
\[
                 \|P(p)^m\|_{r\to r}\le C(m+1)^2\lambda^m.
\]
If a sequence $Y=P(p)$ on finite graphs satisfies $R(a)$, then
for each $\xi>0$ and fixed $C_0$ and all large $N$,
\begin{equation}\label{base}
 \|vY^m\|_r\le N^\xi\big(\lambda^m\|v\|_r+N^{-\alpha}\|v\|_1\big)
 \qquad(0\le m\le C_0 L).
\end{equation}
If also $\|Y-\Pi\|\le\gamma<1$, then for any fixed $\omega>0$
and some $\zeta>0$ we have
\begin{equation}\label{latebase}
 \|vY^m\|_r\le N^\xi\lambda^m\|v\|_r+
                   2N^{-\alpha}\|v\|_1 \quad(\omega L\le m\le C_0L).
\end{equation}
The coefficient $2$ here may be replaced by $N^{-\zeta}$ for
$Y^m-\Pi$.
\end{lemma}
\begin{proof}
Write $w=w(a)$ and
$W_s=\sum_{|z|\le m}w(z)^s S_z$ over reduced words.
By Lemma~\ref{persist}, $P(p)^m\le\lambda^m W_{2/r}$ entrywise,
and $W_2$ has row and column sums at most $2m+1$.
We show $\|W_1\|_{2\to2}\le C(m+1)^2$ on the infinite graph.

For $m\ge1$ increase $b_2(a)$ by $1/m$. Call the resulting list
$w'$ and put $z_*=b'+\sum a_j w'_j$. Smoothness and the derivative
above give $z_*-\rho(a)\asymp m^{-2}$ (the second derivative is
strictly positive). The tree column of $(z_*I-P(a))^{-1}$ is
$w'(z)/b'$ by substitution and square summability, since
$w'_j<w_j$. For $|z|\le m$, $w'(z)\ge c w(z)$ by smoothness.
Project the positive power series of this inverse, grouping paths
by their reduced words. It dominates $cW_1$ and has norm $O(m^2)$.

In the finite case fix $m$ first. Truncate the tree series after
$D m^3$ steps. Each omitted entry is at most
$C m^2 e^{-c Dm}$ by the tree norm, less than half the required
lower bound on words through length $m$ for fixed sufficiently
large $D$. For inputs supported on $|U|\le N^{1-\delta}$,
$\delta>0$ fixed, the retained paths all lie in the $Dm^3$-neighbourhood
$V$ of $U$. The principal matrix of $P(a)$ there has norm at most
$\rho(a)+o(1)+|V|/N$, eventually below
$(\rho(a)+z_*)/2$. Its truncated series costs $O(m^2)$.
This proves the same $W_1$ row bound on such inputs.

For $v\ge0$, $\theta=2\alpha$, applying H\"older entrywise and then
to the output norm gives
\[
 vW_{2/r}\le(v^rW_2)^{1-\theta}(v^{r/2}W_1)^\theta,\qquad
 \|vW_{2/r}\|_r\le C(m+1)^2\|v\|_r.
\]
Here $1/r=1-\theta+\theta/2$. This proves the infinite assertion.
For the finite one take a fixed large block length $m_0$ so the
resulting coefficient is at most $(\lambda e^\epsilon)^{m_0}<1$
for a small $\epsilon>0$. Apply the estimate to the entries of
$|v|$ above $\|v\|_1 N^{-1+\delta}$ and use contraction on the
rest, whose norm is at most $\|v\|_1N^{-\alpha(1-\delta)}$.
Iterate, using $\ell^1$ contraction, and drop a final incomplete
block by $\ell^r$ contraction. Choosing $\epsilon,\delta$ small
compared with $\xi$ proves \eqref{base}.

For the centered estimate reserve $\lfloor e L\rfloor$ steps
with $0<e<\omega$ and $e\log(1/\lambda)<\xi/3$. Apply \eqref{base}
with a smaller exponent $\xi'<\min(\xi/3,\alpha e\log(1/\gamma))$
on the preceding steps, then \eqref{contract}. This gives the
stated improvement with some $\zeta>0$. Adding back the uniform
row gives \eqref{latebase}.
\end{proof}

Applied at $(A+\delta)L$ for arbitrarily small fixed $\delta>0$,
the centered bound with $\xi$ small proves the forced-time assertion
of Theorem~\ref{several}. Indeed $R(\overline S)$ follows from
the common Lipschitz bound on the norms in the weights.
\section{A branch that delays just one coordinate}\label{branches}

For the data of Theorem~\ref{several}, write $F_i$ for the
\emph{list} of tree ratios at $(p_i,r_i)$ and put
$v_i=F_i^{r_i/2}=w(a_i)$. Other subscripts on the parameters
have the corresponding meaning. A cone is a vertex together with
all its descendants in the rooted tree. A chord joins two vertices
of equal depth, replacing one forward port at each endpoint and
discarding the two forward subtrees beyond those ports. We keep
the tree words for the remaining vertices. All distances used to
place chords are original tree distances.

\begin{lemma}[Selective branches]\label{branch}
For every sufficiently large integer $m$ one may choose $k$
disjoint cones at a common bounded depth below a root $x$ and a
list of chords in each cone, ordered by increasing depth with ties
arbitrary. The following properties hold for every choice of initial
segments of these lists, using ordinary trees at all unused ports.
\begin{enumerate}
\item All changed endpoints have depths between $c_1m$ and $m+O(1)$.
The endpoints of each chord are joined by an original tree path
of bounded length that survives.
\item On the resulting infinite graph the norm at every $q\in S$
is at most $\rho(q)$. At $a_i$ the same holds when list $i$ is empty.
\item With all of list $i$ installed, for some $l_i\le m+O(1)$
the row from $x$ at that time, even restricted to paths entering
the specified cone along its initial path and then staying in it,
has $\ell^{r_i}$ norm at least $\lambda_i^{l_i} e^{g m}$ for
the walk $p_i$. Here $g>0$ is fixed.
\item If $B_{-i}$ consists of the chord endpoints from the other
lists, then in the original tree
\begin{equation}\label{rare}
                   \sum_{z\in B_{-i}}F_i(z)^{r_i}\le e^{-b m}
\end{equation}
for a fixed $b>0$.
\end{enumerate}
The constants depend only on the fixed data.
\end{lemma}

\begin{proof}
First design a complete marked tree for each target separately.
Suppress its index, writing $(p,r)$ and $v=F^{r/2}$.
The protected set is $J=\overline S\cup\{a_j:j\ne i\}$.
Its critical lists have compact closure $K$ in $[0,1]^d$ excluding
$v$, since $w\mapsto p$ is continuous at interior critical lists.

\paragraph{Separation of word weights.}
For each $w\in K$ the matrix
\[
 B^w_{ij}=\1_{\{j\ne i^*\}}\,w_j^2
                \frac{1+w_i^2}{1+w_j^2}
\]
is stochastic by \eqref{param}. The entrywise geometric mean
of $B^w,B^v$ is substochastic with spectral radius strictly below
one. Otherwise a nonnegative eigenvector at a positive maximum
forces row equality in Cauchy--Schwarz and propagates the maximum
to all $B^v$ successors. Irreducibility then gives identical rows
everywhere. Comparing any two columns in a row allowing both
shows that the lists $w_j^2/(1+w_j^2)$ and $v_j^2/(1+v_j^2)$ are
proportional, hence identical, a contradiction. The argument
includes boundary lists. A power with row sums strictly below one
works uniformly by compactness and substochasticity. Telescoping
the diagonal factors gives
\[
 \sup_{w\in K}\sum_{|z|=j}w(z)v(z)\le C e^{-2\gamma_0 j}
\]
for some $\gamma_0>0$. Call $z$ bad if
$\sup_{w\in K} w(z)^2>e^{-\gamma_0 |z|}v(z)^2$.
The total $v(z)^2$ over bad words of length $j$ is at most
$Ce^{-c j}$. Indeed choose a maximizer separately for each of
at most $(j+1)^d$ letter-count vectors and use the last display.

\paragraph{The rule.}
Fix $s>0$ small, then $j_0$ large and finally $D$ large.
A word is eligible if none of its suffixes of length at least
$j_0$ are bad. Suppress marks through depth $\lfloor sm/16\rfloor$.
In increasing depth mark an eligible remaining vertex unless it
has a marked ancestor at distance at most $D$. Below every mark
place a chord between two descendants $D$ levels farther down in
different first branches. Prior deletions cannot obstruct these
descendants by the exclusion rule. For distinct allowable first
letters $i,j$ choose $l\notin\{i^*,j^*\}$ and use $ilj,jli$
followed by the same continuation starting with $l$. After a
bounded connector use a periodic reduced continuation containing
all letters. One can join any two prescribed letters by inserting
a letter avoiding two forbidden values, including across the period
boundary. The two words have equal letter counts. Choose a port and
its inverse avoiding the common parent port, possible since $d\ge3$.
Perform this first without an upper depth cutoff.

\paragraph{Protection.}
Let $B$ denote the set of endpoints. For $w=w(q)$, $q\in J$,
let $E_0$ be the energy \eqref{energy} on the surviving tree,
before counting chord terms. We claim
\begin{equation}\label{trace}
             \sum_{z\in B} f_z^2\le (1+o_D(1)) E_0(f)
\end{equation}
uniformly in the protected lists. Use the root value and the
normalized edge differences in \eqref{energy} as Euclidean
coordinates. The row for $f_z$ has entries
$\sigma_u w(u,z)$ for ancestors $u$, including $z$, with
$\sigma_o=1$, $\sigma_u^2=1-w_{\rm last}^2$ otherwise and
$w(u,z)$ the path product. Its squared norm telescopes to one.
Distinct endpoints are at tree distance at least $D$ by the rule
on comparable marks and the separation of incomparable subtrees.
The terms closer than $D/3$ in the rows therefore have disjoint
supports and give operator norm at most one.

For each remaining distance $h$ the columns have disjoint supports,
so bound their squared norms. For $D/3\le h<D$ a given ancestor
has at most two endpoints in question because their mark is
determined. Each squared product is $O(e^{-c_d h})$ from the
periodic ending. Indeed the product of all letters is uniformly
below one on the compact critical surface. For $h\ge D$, sum first
to marks at distance $h-D$. The squared products sum to at most
two, improved to $2e^{-\gamma_0(h-D)}$ for $h-D\ge j_0$ by
eligibility and \eqref{levels}. The last $D$ letters cost
$O(e^{-c_dD})$. Summing square roots over $h$ proves \eqref{trace},
first for finite endpoint subsets. Each chord adds at worst
$-w_j(f_y^2+f_z^2)/(1+w_j)\ge-(f_y^2+f_z^2)/2$.
Thus for large $D$ the full energy is nonnegative, proving
protection. The estimate works with any earlier truncation retaining
whole chords. Restoring unused subtrees introduces no marked
endpoints in them.

\paragraph{Many eligible prefixes or small mass.}
For $j_0$ sufficiently large the set $\mathcal B_m$ of words of
depth between $sm$ and $m$ with at most $sm/4$ eligible nonempty
prefixes satisfies
\begin{equation}\label{badmass}
                  \sum_{z\in\mathcal B_m} F(z)^r\le e^{-b_0m}.
\end{equation}
Each ineligible prefix ends in a bad interval of length at least
$j_0$. Repeatedly choose a longest such interval and discard those
meeting it. An interval of length $h$ removes ones with right
endpoints in a stretch of length at most $3h$. The selected
disjoint intervals therefore cover at least $sm/4$ positions.
For $j$ specified intervals and fixed word length, dropping
reduction at block boundaries gives mass at most
$2^{j+1}C^j e^{-c sm/4}$ by \eqref{levels} and the bad-word bound.
There are at most $\binom mj^2$ choices, $j\le m/j_0$.
Using $\binom mj\le(em/j)^j$ and summing proves \eqref{badmass}.

\paragraph{Gain.}
Use $H$ from Lemma~\ref{persist} on the surviving words.
Writing $P$ for the modified walk at $p$, we have
\[
 W(z)=PH(z)/(\lambda H(z))\ge1+\zeta\1_{\{z\in B\}}
\]
with a fixed $\zeta>0$. At the two ends the $G$ values agree
and the difference of the $C$ values is
$O((\max_j F_j^{2-r})^{D-3})$ by the common suffix. Each removed
outward ratio was bounded strictly below one by \eqref{ratio}.
At unchanged vertices $W=1$. The stochastic tilt
$\widetilde P(z,y)=P(z,y)H(y)/PH(z)$ has all its nonzero entries
bounded below by a fixed $\delta>0$. For the tilted process from
the root and the original row $\mu_m$,
\begin{equation}\label{tilted}
 \sum_{z\in U}\mu_m(z)H(z)=
 \lambda^m\widetilde{\mathbb E}\left[\1_{\{X_m\in U\}}
                          \prod_{j<m}W(X_j)\right].
\end{equation}
Since $p\in J$, protection bounds $\|\mu_m\|_2\le\rho^m$.
Thus the probability under the tilt of depth less than $sm$ is
at most
\[
 C\sqrt{2m+1}\,(\rho/\lambda)^m
           \exp\big((2-r)sm\max_j\log(1/F_j)/2\big).
\]
Here $H^2\le C_*^2 F^r F^{-(2-r)}$. Choose $s$ so the rate is
negative, independently of $j_0,D$.

Every marked proper prefix of the terminal word has been visited,
since a chord entering its cone from outside would require a mark
at most $D$ levels above it. After the suppressed levels each eligible
prefix is within $D$ levels below a mark or is itself marked.
Thus at depth at least $sm$, fewer than $sm/(8(D+1))$ visits to
marks before time $m$ imply membership in $\mathcal B_m$, allowing
one terminal mark. Otherwise there are at least $a m$ visits to
endpoints before $m$ except with exponentially small probability,
for some $a>0$. Indeed from each mark prescribe a descent of $D$
steps to an endpoint. For $0\le j<m-D$ the indicator of a
successful descent from a mark at $j$ has conditional expectation
given the history through $j$ at least $\delta^D$ times the mark
indicator. Subtract the conditional expectations and sum separately
on each residue class modulo $D$. The differences are bounded
martingale differences since the outcomes are known by $j+D$.
Azuma's inequality and a union bound give the assertion, losing
at most $D$ final visits.

Either membership in $\mathcal B_m$ or at least $am$ endpoint
visits has tilted probability at least $1/3$ for large $m$.
Use \eqref{tilted} on $\mathcal B_m$ in the first case and on all
words through level $m$ in the second. The corresponding
$\ell^{r'}$ norms of $H$ are bounded by $C_*e^{-b_0m/r'}$ and
$C_*(2m+1)^{1/r'}$. H\"older, with gain $(1+\zeta)^{am}$ in
the second case, gives $\|\mu_m\|_r\ge\lambda^m e^{g_0m}$
for some $g_0>0$. We may now discard all chords deeper than $m$,
which cannot affect the first $m$ steps.

\paragraph{Extracting one branch.}
Split the row at the last departure from the root. The return
term is at most $\rho^m$. A departure after $j$ steps has factor
at most $\rho^j$ times the probability of its first edge. The
rest is a row in a child cone killed on leaving it. Summing
$(\rho/\lambda)^j$ shows that at least one such row of length
$l<m$ has norm at least $c\lambda^l e^{g_0m}$. No chord crosses
between child cones because the initial levels were suppressed.
Use only this child cone from the construction for each index.

Choose disjoint prefixes at a common fixed depth $K_0$ with the
required last letters. This is possible by using distinct shorter
prefixes and two-letter extensions. Identify the chosen cones
by colour, so following each prefix costs a bounded positive
factor. This proves the gain with a smaller $g$. For protection
combine \eqref{trace} on the common rooted tree. The near rows
remain disjoint. In the remote bounds, for ancestors strictly
above a cone entrance use the bound from that entrance with
distance reduced by at most $K_0$, summing over at most $k$ cones.
This adds $o_D(1)$ to the norm bound. One common $D$ works by
choosing $K_0$ for all possible last letters first. For a test
$a_i$ this argument applies when list $i$ is absent.

Finally a mark of another list at original depth $j\ge sm/16$
passed the full-length suffix test against $w(a_i)$. The sum of
$w(a_i)^2$ products to such marks is at most
$2e^{-\gamma_0 j}$ by \eqref{levels} for that list's target.
Changing the first letter to the fixed prefix costs at most a
constant for this fixed interior test. There are two endpoints
per mark. Summing gives \eqref{rare}. All these arguments remain
valid with truncated lists in the assertions that allow them.
\end{proof}
\section{Finite realization and the effect of distant changes}

We give the finite construction and estimates with their order of
choices. A partial graph is completed by attaching disjoint fresh
trees at every unused port. There is one external random graph
input, the strong convergence theorem of Bordenave and Collins
\cite[Theorem~2]{bc}.

\paragraph{Initial graphs.}
Use independent uniform permutations for the two-element colour
orbits with inverses on reversal, and independent uniform perfect
matchings for self-inverse colours. For each fixed $q\in\cP$ the
nonconstant norm converges in probability to $\rho(q)$ by
\cite{bc}, with scalar coefficients $q_j$. Convergence is uniform
over $\cP$ by a finite net and the common Lipschitz bound.
Simplicity has probability bounded below. To see this, count
unrooted compatible coloured loops and pairs of parallel edges
once each. A fixed pattern with $e$ distinct edges has probability
$(1+O(1/N))N^{-e}$ by sampling without replacement in each
permutation or matching. The first moment tends to a finite
$\beta_0$. Disjoint patterns in factorial moment $j$ contribute
$\beta_0^j+o(1)$, and overlapping distinct cycles have more edges
than vertices in an overlapping component, costing $O(1/N)$.
Bonferroni gives limiting avoidance probability $e^{-\beta_0}$.

For $n_0$ prescribed centres and radius $H$, the exploration of
their balls uses at most $M=C n_0 d^{H+1}$ partner exposures.
When $M^2=o(N)$ the chance of any collision is $O(M^2/N)$,
including contours of the balls by exposing one extra level.
We can therefore fix a deterministic simple graph $Y$ at each
large even order, with uniform spectral convergence and with these
disjoint original tree balls. We use the same letter for a graph
and its transition matrix at a specified weight.

\paragraph{Switching and localization.}
For a chord between vertices $a,b$ with unused forward ports,
switch the two old colour edges $a\to u,v\to b$ to
$a\to b,v\to u$, including their reversals. In a matching this
switches the two pairs. The detached subtrees are joined just to
one another. For a prefix of a list all required forward subtrees
are still free of changes, by depth order and the deletion rule.
The old distance between $u,v$ is at most $2D+2$ via $a,b$.
There are no loops or parallel edges. No later switch uses a
detached subtree.

Here is a useful spectral observation. Suppose the set $B$ of
vertices where rows may change has an $R$-neighbourhood of size
$o(N)$ in the new graph $X$, with $R\to\infty$. Suppose the
principal norm there is bounded by $\rho(q)+o(1)$. Write
$\theta=(\pi/2)\min(\dist(\cdot,B)/R,1)$,
$(\chi,\psi)=(\cos\theta,\sin\theta)$. For mean-zero unit $f$,
\begin{equation}\label{ims}
 |\langle f,Xf\rangle|
 \le |\langle\chi f,X\chi f\rangle|+
      |\langle\psi f,Y\psi f\rangle|+\pi^2/(8R^2).
\end{equation}
Indeed the second form is unchanged and the splitting error follows
from $1-\cos(\theta_x-\theta_y)\le\pi^2/(8R^2)$ on edges. The
squared constant projection of $\psi f$ is at most the relative
neighbourhood size since $f\perp\1$. Thus $R(q)$ follows from the
original spectral bound and the tree lower bound. This estimate
is uniform in $q$ when its inputs are uniform.

\paragraph{Parameters.}
Fix, for each coordinate, $\rho_i<\gamma_i<\lambda_i$.
Take $h=\lfloor\kappa L\rfloor$ with
$0<\kappa<\min(1/(20\log d),\min_i A_i/8)$.
Choose $0<\beta<1/10$ so small that for every $i$
\begin{equation}\label{choice}
       3\beta<\kappa\log(\lambda_i/\gamma_i),\qquad
       2\beta<1-\alpha_i.
\end{equation}
Take $m=\lfloor\kappa' L\rfloor$, where
$0<\kappa'<\min(\kappa/4,\beta/(4\log d))$,
and $0<\sigma<\beta/4$. Use $n_0=\lfloor N^\sigma\rfloor$
centres and $H=3h+10$ in the initial graphs. Then $M^2=o(N)$.
Install the lists of Lemma~\ref{branch} at each centre with
arbitrary prefix lengths. Even including the detached neighbours
the union $B$ of changed rows has size at most $N^\beta$, by
the number of words through depth $m+O(1)$.

All rooted walks through time $h$ have exactly the infinite model
law at their own centre. Distances from a centre change by at most
one per step in original depth while inside its ball, since chord
ends and detached pairs have equal depth. In the
$\lfloor\sqrt L\rfloor$-neighbourhood of the changed rows the
pieces embed in the infinite models or in disjoint trees from
detached pairs. No path in this neighbourhood can meet an original
ball boundary. Its size is $o(N)$. Lemma~\ref{branch} and
\eqref{ims} therefore give $R(S)$ uniformly in all choices,
including intermediate single switches. At $a_i$ they also give
$R(a_i)$ if no list $i$ is used anywhere. For large $N$ each
nonconstant norm at $p_i$ is bounded by $\gamma_i$. This implies
connectedness and aperiodicity.

\subsection{Comparison with a single active list}\label{decouple}

Fix a centre $x$ and a coordinate $i$. Let $X$ be the full
configuration and $Z$ the graph with just the chosen prefix of
list $i$ at $x$, no other changes anywhere. We prove, uniformly
over the choices, for any fixed $C_0>A$,
\begin{equation}\label{comparison}
 U_X(x,t)\asymp U_Z(x,t)
       \qquad(A L/2\le t\le C_0 L)
\end{equation}
at $(p_i,r_i)$. Suppress $i$ on $\rho,\gamma,\lambda,\alpha,r,A$.
The loss in \eqref{comparison} is bounded independently of $N$,
which matters for additive time accuracy.

\paragraph{Late contact with changed rows.}
Let $V$ be either configuration. For $j\le C_0L$ the probability
from any start of being in $B$ at time $j$ is at most
\begin{equation}\label{smallset}
                  N^{\beta/2}\gamma^j+N^{\beta-1}.
\end{equation}
Use the centered Euclidean bound and Cauchy--Schwarz. Comparing
$V^k$ to $Y^k$ by the power difference formula of
Lemma~\ref{switch}, using \eqref{base} on the remaining $Y$ rows,
gives, for $0\le k\le C_0L$ and any small fixed $\xi>0$,
\begin{equation}\label{crude}
 U_V(k)\le C N^{\beta/2+\xi}(\lambda^k+N^{-\alpha}).
\end{equation}
Indeed the geometric terms sum by $\gamma<\lambda$ and
$O(LN^{\beta-1})$ from the stationary part is negligible,
using the bound one on any probability row.

For paths of length $k$ that visit $B$ at any time $j\ge h$,
bound the terminal subrow by summing \eqref{smallset} times
$U_V(k-j)$ over $h\le j\le k$. Using \eqref{crude} on the geometric
part and the bound one on the stationary part gives
\begin{equation}\label{ignore}
          O(N^{-b_1})(\lambda^k+N^{-\alpha})
\end{equation}
in $\ell^r$ norm, for some $b_1>0$ and all small enough $\xi$.
The coefficient of $\lambda^k$ is bounded by
$C N^{\beta+\xi}(\gamma/\lambda)^h$, and that of $N^{-\alpha}$
by $C N^{\beta+\xi}\gamma^h+O(L N^{\beta-1+\alpha})$.
This is where \eqref{choice} is used. The set $B$ can include
all rows changed in either configuration.

\paragraph{Early contact in another cone.}
Let $I$ be the original ball through depth $K_0-1$ at $x$,
where $K_0$ is the common cone entrance depth. Its size is fixed.
We use the entire ball because the paths to two cone entrances
may share their first edge. For $y\in I$ consider paths from $y$ of
length $k$ avoiding $I$ at all positive times. Call a path affected
if it visits a row changed between $X$ and $Z$. Until time $h$
only another list at $x$ is reachable among these differences.
To reach such a row the path has to meet a chord endpoint of
another list first, allowing equality. This holds also in $Z$
because the detached neighbours lie beyond those endpoints in
the original tree.

For $l\le h$ the subrow of these avoiding paths that have met such
an endpoint by $l$ has norm at most
\begin{equation}\label{early}
           C(l+1)^3 e^{-b m/r}\lambda^l .
\end{equation}
Split at the first such meeting at $j\le l$. Before it the path is
an original tree path, since avoiding $I$ prevents travel between
different cones. The norm of the first-contact subrow is bounded
by $C\lambda^j e^{-bm/r}$ by the tree upper bound and \eqref{rare}.
Starting at $y$ instead of $x$ removes at most a fixed number of
letters in the products. For the rest of the path through time
$l$, use the infinite model with list $i$ absent and the other
lists as in $V$. It agrees on this cone. It is protected at $a_i$,
so its full operator bound from Lemma~\ref{block} is at most
$C(l-j+1)^2\lambda^{l-j}$. Summing proves \eqref{early}.

For $k\ge h$ and no visit to $B$ at or after $h$, continue the
subrow at $h$ using the original graph $Y$ as an entrywise upper
bound. Its mass is at most one. For $k-h\ge\omega L$, where
$\omega=A/8$, \eqref{latebase} and \eqref{early} bound its
terminal norm by $C(N^{-b_2}\lambda^k+N^{-\alpha})$ for a small
$b_2>0$, choosing $\xi<b\kappa'/(2r)$. Indeed the coefficient
of $\lambda^k$ is at most $C N^\xi(h+1)^3 e^{-b m/r}$.
For $0\le k-h<\omega L$, \eqref{base} instead gives
$C(N^{-b_2}\lambda^k+N^{-\alpha+\xi})$. The second term is
$O(N^{-b_2}\lambda^k)$ after decreasing $b_2$, since
$\kappa+\omega<A/2$ and $\xi$ is small. For $k<h$ just use
\eqref{early}. Together with \eqref{ignore}, reducing $b_2$ also
below $b_1$, this bounds every affected avoiding subrow in either
graph by
\begin{equation}\label{affected}
                      C(N^{-b_2}\lambda^k+N^{-\alpha}).
\end{equation}

\paragraph{Restoring returns.}
Split $X^t(x,\cdot)$ at the last visit to $I$, say at $y$ at
time $s$. Its prefix probability is bounded by
$X^s(x,y)\le\gamma^s+1/N$. The avoiding tail with no affected
row is entrywise bounded by $Z^{t-s}(y,\cdot)$, with norm at
most $C U_Z(x,t-s)$ by prepending the original path from $x$ to
$y$ of bounded length and probability bounded below, then using
contraction. This is valid also when $t=s$. The affected tail
satisfies \eqref{affected}. The $1/N$ terms contribute $O(L/N)$
by the probability bound. Thus
\[
 U_X(x,t)\le C\sum_{s=0}^t\gamma^s
       \big(U_Z(x,t-s)+N^{-b_2}\lambda^{t-s}+N^{-\alpha}\big)+O(L/N).
\]
After summing the geometric series,
Lemma~\ref{persist} absorbs $N^{-b_2}\lambda^t$ since $t=O(L)$.
The other terms sum by \eqref{persistback} and $\gamma<\lambda$.
Interchanging $X,Z$ proves \eqref{comparison}.

\subsection{Assigning the times}

Use threshold one. For each centre and each coordinate alone, move
through the prefixes of its list in the original finite graph.
The empty choice gives time $(A_i+o(1))L$ uniformly, by the base
spectral tests and Lemma~\ref{block}. With the full list the time
exceeds $(A_i+2\eta)L$ for a common $\eta>0$. Indeed at any
time $t\ge l_i$ of order $L$ the uncentered norm is at least
\[
 c(t+1)^{-\alpha_i}\lambda_i^t e^{g m}
\]
by Lemmas~\ref{branch} and \ref{persist}. Take
$2\eta\log(1/\lambda_i)<g\kappa'$ for every $i$.
The time increases by at most a constant in each forward step,
by the rooted part of Lemma~\ref{switch} since all four old ports
are within distance $2D+2$. No lower bound on a forward increment
is needed. Choose the first prefix crossing each assigned time.
Take $\tau_i(N)$ to be the maximum of the empty times over centres.

Install these prefixes simultaneously. At the thresholds of
either walk we are in the range of \eqref{comparison} for a fixed
large $C_0$, by the universal lower bound and the gap. Thus
\eqref{contract} converts the row comparison to a bounded change
of times. This proves the prescriptions at every fixed threshold.
The tree-ball assertion follows from suppression and $m\asymp L$.

\paragraph{Worst starts.}
Use just one centre. Regard the vector of worst times as a map
on the integer box of prefix lengths. On the face with coordinate
$i$ zero the spectral test $R(a_i)$ holds uniformly, so the $i$th
time is $(A_i+o(1))L$ there. On the opposite face the gain persists
independently of the other choices. Take the lower endpoint to be
the maximum over the zero face. Adjacent values of this map differ
by $O(1)$ in every coordinate by the two-sided part of
Lemma~\ref{switch}. Extend multilinearly on unit cells. For any
target vector in the asserted box the difference from the target
has opposite weak signs on corresponding faces. To find a zero,
subtract the difference from the argument, project coordinatewise
back to the box and apply Brouwer's fixed point theorem. At a
fixed point the face signs force equality even in boundary
coordinates. A corner of the cell containing the zero has all
times within $O(k)$ times the fixed edge bound. This proves the
worst-start assertion.

\subsection{The common higher-norm profiles}

Fix $q\in S$, $\rho=\rho(q)$, $P=P(q)$, and
$z=\max(\rho,\|P-\Pi\|)=\rho+o(1)$. Choose a small fixed $c'>0$
below the common tree-radius coefficient and put $R=\lfloor c'L\rfloor$.
For a sum $Z_t$ of $t$ independent fair signs, the polynomial
identity $u^t=\mathbb E T_{|Z_t|}(u)$ follows by setting
$u=\cos\theta$, $T_j(\cos\theta)=\cos(j\theta)$.
Apply it to $P/z$ on the nonconstant space and to $P_{\rm tree}/z$.
In each case, after removing $z^t$, terms with degree above $R$
cost at most $2\exp(-R^2/(2t))$ in Euclidean norm, hence in
each counting norm from two onwards, by the exponential moment
bound for signs. The shorter uncentered rows agree under the ball
identification. The finite constant projection of the short part
costs at most $N^{-1/2}\exp(R\operatorname{arcosh}(1/z))$,
polynomially small for sufficiently small $c'$. Treat $t=0$
directly by the same projection bound.

The maximum entry of the tree row is at least $\rho^t e^{-o(L)}$
uniformly for $t\le C_0L$ by the even return limit, with the next
even return a lower bound at odd times. Restoring $z^t$ costs
only $(z/\rho)^t=e^{o(L)}$ in this comparison. This proves
\eqref{profiles} and finishes Theorems~\ref{main} and \ref{several}.
\section{What a short initial walk predicts}\label{predict}

The argument for sparse changes also gives a positive result.
Its hypotheses refer to a reference walk. None of its rows need
to be given to the predictor.

\begin{theorem}\label{local}
Fix $p$, $1<r<2$, and $a=\T_r(p)$. Let $X$ be the walk at $p$
on a coloured graph on $N$ vertices. Assume $\|X-\Pi\|\le\gamma$
for a fixed $\rho(p)\le\gamma<\lambda_r$. Suppose there is a
second coloured graph on the same vertices with walks $Y(q)$,
such that $Y(p)$ agrees with $X$ outside at most $b_N$ rows,
$1\le b_N\le N$, and
$\|Y(a)-\Pi\|\le\rho(a)+\delta_N$, $\delta_N\ge0$ tending to zero.
Take any integer $h$ with
\[
 \frac{(1/r-1/2)\log b_N}{\log(\lambda_r/\gamma)}
                    \le h\le A_r(p)L .
\]
For every start $x$, at each fixed positive threshold,
\begin{equation}\label{forecast}
 t_{p,r,x}(\eps)
 =h+\frac{\log\big(N^\alpha\|X^h(x,\cdot)\|_r\big)}
                {\log(1/\lambda_r)}
       +O_\eps\big((\log L)^2+L\sqrt{\delta_N}\big).
\end{equation}
The estimate is uniform over the class with these bounds.
\end{theorem}

In particular a subpolynomial number of changed rows requires
only a sublogarithmic radius for the leading constant. The row
budget determines a sufficient radius. The identities of the
changed rows, the second graph and the value of $\delta_N$ do
not enter the displayed predictor. Compute $X^h(x,\cdot)$ by
ordinary propagation in the observed ball. If there is no integer $h$
in the stated range, the gap gives the elementary alternative of
observing $O(L)=O(\log b_N)$ steps by direct propagation.

\begin{proof}
We first sharpen Lemma~\ref{block} on the reference graph.
Use $Y=Y(p)$, $\lambda=\lambda_r$. For any sufficiently large
block length $m$ put
\[
 \nu=C_1\big(\log(m+1)/m+\sqrt{\delta_N}\big).
\]
Take $C_1$ fixed sufficiently large, then $m$ and $N$ sufficiently
large so $\nu$ is small. We have $\log m=O(\nu m)$.
Increase the critical parameter
$b_2(a)$ by $\nu$ to get $w'$ and $z_*$ as in Lemma~\ref{block}.
Then $z_*-\rho(a)\asymp \nu^2$, and we choose $C_1$ so this gap
is at least $4\delta_N$. There are constants $c,C>0$ with
$\exp(-C\nu)\le w'_j/w_j\le \exp(-c\nu)$, where $w=w(a)$.

\paragraph{Truncating in space.}
For any word $y$ of length at most $m$ the tree resolvent at $z_*$
retains at least half its $(o,y)$ entry when paths reaching level
$2m$ are discarded. Indeed, split at the first visit to a vertex
$u$ on that level. The generating function with factor $z_*^{-1}$
per step for reaching $u$ is at most $w'(u)$ by the first-hit
resolvent quotient. The relative loss is at most
\[
 \sum_{|u|=2m}\frac{w'(u)w'(u,y)}{w'(y)}
             \le 2(m+1)\exp(-2c\nu m).
\]
After cancellation, the summand is the squared product from the
last common ancestor of $u,y$ to $u$. For each possible ancestor
use \eqref{levels} and at least $m$ remaining letters.
Here $C_1$ is large enough to make the bound less than $1/2$.

For inputs supported on at most $N\exp(-C_3m)$ vertices, their
$2m$-neighbourhood occupies at most an $\exp(-m)$ fraction for
$C_3$ sufficiently large. This is $o(\nu^2)$.
The principal matrix of $Y(a)$ there has norm below $z_*-c'\nu^2$.
Project the retained paths, which all stay in that neighbourhood,
and dominate the corresponding $W_1$ by its resolvent times
$C\exp(C\nu m)$, since $w'(y)\ge \exp(-C\nu m)w(y)$.
The resolvent norm is $O(\nu^{-2})$ by the gap to $z_*$. Interpolating with $W_2$
as in Lemma~\ref{block}, the entire factor on a block apart from
$\lambda^m$ is at most $\exp(C\nu m)$, absorbing all fixed powers
of $m$ and $1/\nu$.

\paragraph{Shorter blocks near the terminal time.}
Split $v$ at threshold $\|v\|_1\exp(C_3m)/N$ as in
Lemma~\ref{block}. The large part has the required support and
the small part contracts. After adjusting constants, for all
integers $m\ge1$, including bounded $m$ by contraction, we get
\[
 \|vY^m\|_r\le
 (m+1)^{C_4} \exp(C_4m\sqrt{\delta_N})\lambda^m\|v\|_r
        + N^{-\alpha}\exp(C_5m)\|v\|_1.
\]
Partition $j\le C_0 L$ steps as follows. With $l$ steps remaining,
take $m=\max(1,\lfloor a_0l\rfloor)$ for a fixed $a_0>0$ small
enough that $C_5m\le(l-m)\log(1/\lambda)$ whenever $m>1$.
There are $O(\log(L+1))$ blocks and
$\sum\log(m+1)=O((\log L)^2)$. A small-part error introduced
at that block pays $\exp(C_5m)\lambda^{l-m}=O(1)$ after the later
blocks, before the common loss from all polynomial and slack
factors. The $\ell^1$ norm never increases. Thus uniformly in $j$,
with $E=(\log L)^2+L\sqrt{\delta_N}$,
\begin{equation}\label{quantbase}
 \|vY^j\|_r\le\exp(CE)
                 (\lambda^j\|v\|_r+N^{-\alpha}\|v\|_1).
\end{equation}

\paragraph{After the observed time.}
Write $B$ for the changed rows. For $j\ge h$ the row
$v_j=X^j(x,\cdot)(X-Y)$ satisfies
\[
 \|v_j\|_1\le2,\qquad
 \|v_j\|_r\le2(b_N^{1/r-1/2}\gamma^j+b_N^{1/r}/N)
             \le 2(\lambda^j+N^{-\alpha})
\]
by the choice of $h$. Restrict the centered Euclidean row to $B$,
add the uniform part and use contraction of both walks.
Expand $X^t=X^h Y^{t-h}+\sum_{j=h}^{t-1}X^j(X-Y)Y^{t-1-j}$.
Using \eqref{quantbase} and Lemma~\ref{persist} gives
\[
 U_X(x,t)\le\exp(C'E)
          \big(\lambda^{t-h}U_X(x,h)+N^{-\alpha}\big)
                  \qquad(h\le t\le C_0L).
\]
Indeed $L\lambda^t$ is at most a polynomial in $L$ times
the first term by persistence. The exponential absorbs this cost.

At the predicted real time in \eqref{forecast}, rounded up,
the right side is at most $2N^{-\alpha}\exp(C'E)$, so
\eqref{contract} with the gap of $X$ gives the upper estimate
after $O_\eps(E)$ further steps. That predicted time is at
most $h+A_r L$ and at least $A_r L-O(\log L)$ by persistence.
For the lower bound take $C\log L$ steps before the prediction
to offset the polynomial loss in persistence from $h$. If that
time is earlier than $h$, use $h\le A_r L$ and the universal
lower bound $A_r L-O_\eps(\log L)$ instead.
\end{proof}

\begin{corollary}[Sharp dependence on the number of changed rows]\label{sparse}
Let $p$ be nonuniform, with no self-inverse colours or with
$d=3,4$. Fix $1<r<2$ and $\rho(p)<\gamma<\lambda_r$.
Suppose $b_N\le N$ and $\log b_N/(\log L)^2\to\infty$.
Under the assumptions of Theorem~\ref{local} with
$\delta_N=L^{-2}$ the optimal radius for predicting to additive
$O((\log L)^2)$ is of order $\log b_N$. The lower bound holds
on one graph at two starts with identical coloured tree balls
and separation at least $c\log b_N$, along orders divisible by
four. The constants can depend on the fixed weights, index and gap.
\end{corollary}
\begin{proof}
Only the lower bound remains. Use the quantitative starting graphs
constructed at the end of Section~\ref{moving}, with the bound
simultaneously at $p$ and $a=\T_r(p)$. In that construction
both weights use the same base, since their orderings agree by
\eqref{param}. The finite intersection of the two spectral events
still has probability tending to one. Require a tree ball of radius
$5m+10$ at a prescribed centre, $m=\lfloor c_0\log b_N\rfloor$
with small fixed $c_0$, and also at all but $o(N)$ vertices by
the one-centre exploration estimate and Markov's inequality.
Use the single marked tree of Lemma~\ref{branch} through depth $m$
at the prescribed centre. There are at most $C d^{m+1}\le b_N$
changed rows, also at most $N^{1/4}$, and \eqref{ims} with radius
$m$ gives $\|X-\Pi\|\le\gamma$ eventually. By the gain and
persistence this start needs at least $A_r L+c_1 m$ steps,
absorbing $O(\log L)$.

In the unmodified graph the time at threshold $\eps/2$ is at
most $A_r L+O_\eps((\log L)^2)$ by \eqref{forecast} with
zero changes, $b_N=1$ and $h=0$. The average probability of
hitting a changed row by $C_0L$ there is at most
$(C_0L+1)N^{-3/4}$ by stationarity. All but $o(N)$ starts have
probability at most $N^{-2/3}$. Choose such a start with the
specified original tree ball. Its ball through depth $m$ remains
a tree if it is also further than $m$ from every change, excluding
only $O(N^{1/4}d^{m+1})=o(N)$ original vertices. Coupling the
walks until a changed row, its density error changes by at most
$2N^\alpha N^{-2/3}=o(1)$. The first centre keeps a tree ball
of radius $c_2m$ by suppression, proving the claim.
\end{proof}
\section{Exactly which single constants can occur?}\label{interval}

Fix $1<r<2$, $p\in S\subseteq\cP$. We give an extremal formula
with a purely finite walk in its objective. A core $C$ is a
nonempty finite simple partial coloured graph with distinct ports
and the same reversal convention. Write $K_C(p)$ for the matrix
on $C$ killed at missing ports, $C^\infty$ for its completion.
For $\delta>0$ call the core admissible if
\begin{equation}\label{admissible}
              \|P_{C^\infty}(q)\|\le\rho(q)+\delta
                          \qquad(q\in S).
\end{equation}
For each $m\ge1$ define
\[
 H_\delta(m)=\inf_{C\ {\rm admissible}}
 \max\left\{\log |C|,\,
       -\frac{1}{\alpha}\log\max_y\|K_C(p)^m(y,\cdot)\|_r\right\},
 \quad
 B=\lim_{\delta\downarrow0}\limsup_{m\to\infty}\frac{m}{H_\delta(m)}.
\]
Use $-\log 0=+\infty$. The first cost counts vertices and the
second measures loss of the unnormalized row, including escape.
No stationary law or finite-graph mixing time enters this formula.

\begin{theorem}[Interval theorem]\label{range}
Among graph sequences with $R(S)$, the attainable limits of
$t_{p,r}(\eps)/\log N$ are exactly $[A_r(p),B]$. The same interval
is obtained for starts of one's choice. Orders may run through a
subsequence. The limit, when it exists, is independent of the fixed
positive threshold. Moreover
\[
 A_r(p)\le B\le\frac{1}{2\log(1/\rho(p))},\quad
 B=A_r(p)\ \Longleftrightarrow\ \T_r(p)\in\overline S.
\]
\end{theorem}

For finite $S$ each admissibility test is a finite quadratic form
test. In the energy formula replace $b_2(q)$ by the larger solution
$b$ for which $b+\sum q_j w'_j=\rho(q)+\delta$, where
$q_j=bw'_j/(1-(w'_j)^2)$. The solution is unique on that side
by the derivative in Section~2. Nonnegativity on the core of
$E_{w'}$ is equivalent to \eqref{admissible} at $q$. Each added
vertex contributes a nonnegative square, and multiplying by
successive ratios extends core values with zero additional energy
in $\ell^2$, since the ratios are strictly subcritical. Truncation
approximates this extension. At fixed $m$ the tree ball of radius
$m$ gives a finite bound on the cost, hence one can restrict to
finitely many cores by the first term. This is a variational
description, with no effective rate for the two limits.

\begin{proof}
For small $\delta$, compression at $p$ and interpolation with the
substochastic $\ell^1$ bound give
$\|K_C(p)^m\|_{r\to r}\le(\rho(p)+\delta)^{2\alpha m}$.
Thus $H_\delta(m)\ge2m\log(1/(\rho+\delta))$, and the tree ball
and Lemma~\ref{persist} give $H_\delta(m)=O(m+1)$ uniformly.
Monotonicity in $\delta$ and the claimed upper bound follow.

\paragraph{Extracting an admissible core.}
On a sequence with $R(S)$ spectral convergence is uniform over
$S$ by total boundedness and the Lipschitz estimate. Suppose $C$
is induced on any set of size at most $N^{1-e}$ with fixed $e>0$.
Its completion satisfies \eqref{admissible} with $\delta=o(1)$,
uniformly over such sets. Indeed its natural colour map to the
finite graph extends by following all missing edges and then their
tree continuations. This is a bijection on ports at every vertex.
For a test supported within distance $R=\lfloor\sqrt L\rfloor$
of $C$, replace values in each fibre by their Euclidean norm.
Cauchy--Schwarz on each lifted edge matching bounds the absolute
form by the finite form of this nonnegative vector. Its support has
size at most $|C|\,O(d^{R+1})=o(N)$, so its squared projection on
constants is $o(1)$ for unit tests. Beyond the core the pieces are
trees. The same trigonometric splitting as \eqref{ims}, using
distance to $C$, finishes the claim.

Take a subsequence with worst-time limit $T$ and use threshold
one. For small fixed $u>0$ put $m=t_{p,r}(1)-\lfloor uL\rfloor$.
At a worst start $x$ the distance one step before the crossing
exceeds one. Applying \eqref{contract} from $m$ up to that step
shows that $U_P(x,m)\ge N^{-\alpha+c u}$ for a fixed $c>0$ and
all large $N$. For small fixed $\eta>0$ include in $C$ every
vertex where any row $P^j(x,\cdot)$, $0\le j\le m$, has entry
at least $N^{-1+\eta}$. Then $|C|\le(m+1)N^{1-\eta}\le N^{1-\eta/2}$.
The first-exit subrow at each step has all entries below
$N^{-1+\eta}$ and mass at most one. Its contribution to the
terminal norm is at most $N^{-\alpha(1-\eta)}$ by contraction.
Choose $\alpha\eta<cu/2$. Even summed over steps this loses
$o(N^{-\alpha+cu})$. Thus the killed row at $m$ has norm at least
$N^{-\alpha}$, and for every fixed $\delta>0$ eventually
$H_\delta(m)\le L$. Let $N$ grow, then $\delta,u$ decrease to
zero. This proves $T\le B$. The universal lower bound and the
same upper bound apply to any chosen starts.

\paragraph{Implanting a growing core.}
Choose $\delta_j\downarrow0$, $m_j\to\infty$ and minimizing cores
with $m_j/H_{\delta_j}(m_j)\to B$. Abbreviate $H=H_{\delta_j}(m_j)$.
Take the next even order $n$ at or above $\exp(H+\sqrt H)$,
and $R=\lfloor H^{1/4}\rfloor$. On an initial graph of this order
with all spectral limits minimal we can choose $|C|$ centres having
disjoint tree balls of radius $4R+4$ and mutual distances greater
than $10R+10$. Indeed for one random centre the exploration
failure probability is $O(d^{8R+12}/n)=o(1)$, so all but $o(n)$
centres qualify with high probability. Greedy packing excludes
at most $|C|\,O(d^{10R+12})=o(n)$ vertices. The positive
probability of simplicity and the uniform spectral convergence
hold as before.

Assign one centre to each core vertex. For each core edge switch
its old two ports to join those centres and to join their detached
neighbours. Distinct ports at a centre have distinct old neighbours.
This works for paired colours as well as matchings, even if both
orientations are used at a centre. At every intermediate step
the graph is simple. The $R$-neighbourhood of all changed rows
has size $o(n)$ and its pieces embed in the completion of the
partial core installed so far or in detached trees. A path cannot
leave the original centre balls within this neighbourhood except
over the installed edges and the detached pairs.

The completion of each prefix of the core edges has norm at most
that of the full completion. Use the identity on core vertices
and extend over the trees by following the colours in the full
completion. This map is locally bijective on ports. The same
fibre Cauchy--Schwarz argument on finite tests proves the inequality,
even if the prefix is disconnected. Consequently \eqref{ims} and
\eqref{admissible} give $R(S)$ uniformly throughout the switches.
In particular the walks at $p$ have nonconstant norms at most a
fixed $\gamma<\lambda$ eventually.

After the final switch some uncentered row at $m_j$ has norm
at least $e^{-\alpha H}$ by the surviving killed paths. Thus
its density distance is at least $\exp(\alpha\sqrt H)-1$.
The upper bound already proved forces worst times divided by
$\log n$ to tend to $B$. Initially they tend to $A$ by
Lemma~\ref{block}. Each switch changes the worst time by $O(1)$
by Lemma~\ref{switch}. Taking a first crossing realizes every
interior constant. Choosing a worst start realizes it also for a
specified starting vertex after relabelling. Threshold independence
follows from \eqref{contract}. Finally the forced-time assertion
and the single-coordinate case of Theorem~\ref{several} give the
equality criterion.
\end{proof}
\section{When the exponent moves with the size}\label{moving}

We quantify two effects that the fixed-parameter statements
do not measure. Put $\ell=-\log\rho(p)$ and
$B_r=B$ of Theorem~\ref{range} with $S=\{p\}$. Throughout this
section $p$ is fixed and nonuniform. Write $\Delta=2-r$ and, for $\Delta>0$, put
\[
              \Psi(\Delta)=\frac{\Delta^5}{\log^5(e/\Delta)}.
\]

\begin{theorem}\label{movingthm}
There are $c,C>0$ depending only on $p$ and the colour
system with the following properties.
\begin{enumerate}
\item For all sufficiently small fixed $\Delta>0$,
\[
             c\Psi(\Delta)\le B_r-A_r(p)\le C\Delta^2 .
\]
For every fixed $1<r<2$ one has $B_r<1/(2\ell)$.
\item Under $\|P(p)-\Pi\|\le\rho(p)+M/L^2$, with $M$ fixed,
a rooted ball of radius
\[
                  \left\lceil C(\Delta L+\sqrt{L\log L})\right\rceil
\]
predicts the time to bounded error for each fixed positive
threshold, uniformly for small $\Delta\ge0$. Use only $N,p,r$
and the principal walk matrix of the ball.
\item Suppose $\Delta=\Delta_N\downarrow0$ with
$\Psi(\Delta) L/\log L\to\infty$. On one graph at every sufficiently
large even order there are two starts with identical coloured tree
balls of radius $\lfloor c\Delta L\rfloor$ and times separated by
at least $c\Psi(\Delta) L$ at $r=2-\Delta$. The graphs satisfy $R(p)$.
If no colour is self-inverse the graphs can be taken with the
quantitative bound in part 2 for some fixed $M$. This also holds
for every colour system of degree three or four along orders
divisible by four.
\end{enumerate}
\end{theorem}

Thus, for instance, with two pairs of inverse colours of probabilities
$(1/3,1/3,1/6,1/6)$, the observation radius is of order
$\Delta L$ even for $\Delta=L^{-a}$ with any fixed
$0<a<1/5$ under the indicated spectral bound. We do not determine
the optimal exponent in the delay or the full crossover.

\begin{proof}
\textbf{A bound on the maximum time.}
Let $\theta=1/r-1/2$. In the sign expansion used for \eqref{profiles}, the centered row of $T_j(P/z)$ has Euclidean
norm at most one and is constant outside the radius-$j$ ball.
It has sum zero. For ball size $V\le N/2$ its exterior $\ell^1$
mass is at most $\sqrt V$, and the exterior $\ell^r$ norm is at
most $\sqrt V(N-V)^{-\alpha}\le V^\theta$. The interior costs
at most $V^\theta$ too. For $V>N/2$ use the whole support.
Thus the counting norm costs $O(d^{j\theta})$, also valid without
centering on the tree or a killed ball by support. Since
$\mathbb E e^{u|Z_t|}\le2(\cosh u)^t$,
\[
 D_{p,r}(x,t)\le C N^\alpha
       \big(z\cosh(\theta\log d)\big)^t,\qquad
 z=\max(\rho,\|P-\Pi\|).
\]
Under $R(p)$ this yields
$B_r\le\alpha/(\ell-\log\cosh(\theta\log d))$ near two.
The constraint in \eqref{param} has nonzero partial derivatives
in $r,b$ at two, so $b_r-b_2\asymp\Delta$. The minimum at $b_2$
is nondegenerate, giving
\begin{equation}\label{quadratic}
                    \log(\lambda_r/\rho)\asymp\Delta^2 .
\end{equation}
Both bounds for $B_r$ therefore have expansion
$1/(2\ell)-\Delta/(4\ell)+O(\Delta^2)$.
Monotonicity of density norms at a common threshold extends the
strict inequality to all lower fixed indices.

\paragraph{Polynomial lower bound for tree returns.}
Let $\mu$ be the spectral measure of the tree root at $p$.
The resolvent calculation of Lemma~\ref{block} gives
$\int(z-u)^{-1}d\mu(u)=1/b(z)$ for $z>\rho$, where $b(z)>b_2$
is the upper branch of the scalar equation. By the nondegenerate
minimum,
\[
 J(y)=\int(\rho+y-u)^{-2}\,d\mu(u)
                   \asymp y^{-1/2}\qquad(y\downarrow0).
\]
Choose a fixed small $a>0$ with $J(ay)-4J(y)\ge c y^{-1/2}$.
Outside $[\rho-y,\rho]$ the difference of integrands is
nonpositive and inside it is at most $(ay)^{-2}$. Thus the interval
has mass at least $c' y^{3/2}$. Taking $y$ of order $1/(t+1)$ gives
the lower bound $c\rho^t(t+1)^{-3/2}$ on even returns.

\paragraph{The predictor.}
Let $Q$ be the principal walk matrix on the proposed ball of
radius $R$. Use the first $t$ with
$N^\alpha\|Q^t(x,\cdot)\|_r\le\eps$.
Take $C_0$ fixed and large so the spectral upper bound gives
mixing before $C_0 L/2$. For $C$ fixed sufficiently large and
then $\Delta$ sufficiently small, the ball size $V$ is at most
$N^{1/2}$ and
$z=\max(\rho,\|P-\Pi\|)+V/N=\rho+O_M(L^{-2})$
bounds $\|Q\|$. In the sign expansion at this scale the discarded
degrees above $R$ cost, before restoring $z^t$, at most
\[
 C_d\sum_{j>R}^t e^{-j^2/(2t)+j\theta\log d}
      \le C_d(t+1)e^{-R^2/(4t)}
\]
for $1\le t\le C_0 L$, since $R\ge4t\theta\log d$.
The short uncentered terms agree. Centering these terms costs at
most $N^{-\alpha}\exp(R\operatorname{arcosh}(1/z))$, polynomially
small in $N$ by the same order of choices.
Applying the sign tail estimate at scale $\rho$ to the full and
killed trees in Euclidean norm shows that the killed tree ball
retains at least half the even return lower bound through $C_0L+2$,
by taking $C$ large so the tail is $O(L^{-5})$.
All these killed return paths project inside the observed ball.
At odd times use the next even return as a lower bound on the
maximum entry by symmetry and substochasticity. Consequently
the prediction for the distance has relative error $o(1)$
uniformly, including time zero, because $(z/\rho)^t=O(1)$.
The estimated norm is nonincreasing, and \eqref{contract} gives a
bounded-step bracket on either side of the crossing. This proves
part 2. The comparison works also against the full tree when the
observed ball is a tree.

\paragraph{Quantifying a single list.}
We track the proof of Lemma~\ref{branch} for one target, testing
only $p$. Use the entire marked tree from its proof, with no cone
extraction. All constants below may depend on $p$. The critical
lists $w=w(p)$ and $v=F(r)^{r/2}$ differ by order $\Delta$.
For the lower bound, if the derivative of every
$y_j(r)=-\log v_j(r)$ vanished at two, differentiating
$\sinh(2y_j/r)/\sinh(2y_i/r)=p_i/p_j$ for unequal coordinates
would contradict strict increase of $u\coth u$. The derivative
of at least one row of $B^v$ must also be nonzero, since
comparing columns in common rows would otherwise give equal
logarithmic derivatives for all $v_j^2/(1+v_j^2)$, hence zero
by normalization. In this row the affinity loses at least
$c\Delta^2$ by the squared difference of square roots.
Every row reaches it along allowed transitions with probabilities
bounded below in boundedly many steps. Thus a fixed power of the
affinity matrix has row sums at most $1-c'\Delta^2$. There is
only one protected list, so the bad-block bound in the proof
holds with $C e^{-c\Delta^2 j}$, without a letter-count factor.

Put $u=\log(e/\Delta)$ and take
\[
 s=c_0\Delta,\qquad j_0=\lceil C_1\Delta^{-2}u\rceil .
\]
Here $c_0$ is sufficiently small by \eqref{quadratic}.
In the rare-prefix count use the actual word length $n\ge sm$.
There are at least $3n/4$ ineligible prefixes, so the extracted
disjoint blocks have total length at least $n/4$. The cost of
specifying them and the factors per block have logarithm at most
$O(n\log j_0/j_0+\log(m+1))$ by the same binomial estimate with
$n$ in place of $m$. Taking $C_1$ large gives total rare mass
at most $\exp(-c\Delta^3 m)$ when $\Psi(\Delta)m/\log(m+1)\to\infty$.

Choose the common endpoint depth $D$ so the $w$-product on each
prescribed descent of length $D$ is between $c_2/j_0$ and
$c_3/j_0$, for small fixed $c_3>0$ and some $c_2>0$.
Indeed, after the bounded connectors use the same periodic word
for all choices, stopping once the largest product is below the
upper threshold. The ratios of products are bounded, and the last
step loses at most a fixed factor. Thus $D\asymp u$.
The remote norm estimate in \eqref{trace} is at most
\[
 C e^{-c D}+ C(c_3/j_0)(j_0+\Delta^{-2})
\]
by summing separately below and above distance $D$.
Choose $c_3$ small enough to keep the whole trace norm below
$\sqrt2$ before squaring. This gives protection.

A point about the chord ratios is essential. The contraction of the
recursion for $C$ alone would require a longer suffix. Instead
the two three-letter prefixes $ilj,jli$ act by affine maps
with \emph{identical} linear coefficient, since the letter counts
agree. The difference of the constant terms is $O(\Delta)$ by
smoothness, since at two these maps are sums of translations.
The common suffix cannot enlarge the difference. Thus the ratio
of $H$ at the two ends is $1+O(\Delta)$ since $C\ge1$.
The upper outward ratio in \eqref{ratio} stays strictly below one,
so the gain factor $1+\zeta$ and a lower bound $\delta>0$ on
tilted steps are uniform. Also $C_*=O(1/\Delta)$ by the recursion.

\paragraph{Reaching a chord with backtracking allowed.}
Following a single prescribed path would give a power depending
strongly on $p$. We use a first-passage calculation instead.
Start at any mark $x$ and let $y$ be one of its prescribed endpoints.
On the unmodified tree use the same function $H$ and its stochastic
tilt. For the first hitting time $\tau$ of $y$ and any
$z\ge\lambda=\lambda_r$ close to $\lambda$, write $w(z;x,y)$ for
the product on this path of the ratios at spectral parameter $z$
on the upper branch. Then
\begin{equation}\label{hit}
 \widetilde{\mathbb E}_x
 \big[(\lambda/z)^\tau\1_{\{\tau<\infty\}}\big]
             =\frac{H(y)}{H(x)}w(z;x,y).
\end{equation}
Indeed, in the untilted walk the generating function for the first
hit with factor $z^{-1}$ per step is the quotient of resolvent
entries at $(x,y)$ and $(y,y)$, by splitting at the first hit.
The tilt contributes $H(y)/(\lambda^\tau H(x))$.

At $z=\lambda$, $w(\lambda;x,y)$ is the $F$-product and is at
least $c/j_0$, since the single-step log ratios differ from the
critical ones by $O(\Delta)$ and $\Delta D=O(1)$.
By \eqref{ratio}, $H(y)/H(x)\ge w(\lambda;x,y)$, so the hitting
probability is at least $c/j_0^2$. Increasing $z$ to
$\lambda+D^{-2}$ reduces \eqref{hit} by at most a fixed factor because the quadratic minimum gives
an $O(1/D)$ change in $b(z)$ and there are $D$ smooth log ratios. Thus there is $c_4>0$ for which
the discounted expectation is at least $c_4$ times the undiscounted
one. Choose $T=\lceil C_4 D^2\rceil$ with
$(\lambda/(\lambda+D^{-2}))^T<c_4/2$. The probability of hitting
by $T$ is at least $c/j_0^2$. Up to the first visit to \emph{any}
endpoint the two tilted walks agree. Thus every mark in the
modified tree gives at least this probability of an endpoint visit
within $T$ steps.

\paragraph{Counting disjoint trials.}
The shallow probability is at most
$C\Delta^{-1}\sqrt{m+1}e^{-c\Delta^2m}$. On at least
$\eta m=sm/(8(D+1))$ visits to marks before $m$, one can run
$n_*=\lfloor\eta m/(2(T+1))\rfloor$ trials for large $m$.
Start at the next visit to a mark through time $m-T-1$, examine
the next $T$ steps, then restart strictly after that interval.
Each trial uses at most $T+1$ visit times and at most $T$ final
times are excluded. Pad with automatic successes if the next
start is unavailable. Each conditional success probability is
at least $q_*=c/j_0^2$ by the stopping-time property, including
the padding. Consequently fewer than $n_*q_*/2$ successes has
probability at most $e^{-c n_*q_*}$ by iterating the conditional
expectation bound $1-(1-e^{-1})q_*$ for the exponential of minus
each indicator. On the many-visits event no padding was used, and
distinct successes count distinct endpoint visit times. Now
\[
 n_*q_*\ge c m\Delta/(D^3 j_0^2)\ge c' m\Psi(\Delta).
\]
As $\Psi(\Delta)m/\log(m+1)\to\infty$, the error probabilities
vanish. The factors in H\"older outside the exponential cost only
$O(\log(m+1))$ on the logarithmic scale. Using the two alternatives
after \eqref{tilted}, with rare mass $\exp(-c\Delta^3m)$ in one
and at least $c m\Psi(\Delta)$ endpoint visits in the other, gives
\begin{equation}\label{varygain}
                   \|\mu_m\|_r\ge\lambda_r^m e^{c\Psi(\Delta) m}.
\end{equation}
The argument applies equally to each fixed sufficiently small
$\Delta$ and all sufficiently large $m$.

\paragraph{Finite examples.}
Take $m=\lfloor L/(100\log d)\rfloor$, two centres with original
tree balls through depth $5m+10$, and install this one list at
the first centre only, stopping at depth $m$. The second centre
keeps a tree ball of radius at least $m$. The construction of
Section~5 and \eqref{ims} apply with localization
radius $m$ and a polynomially negligible volume fraction. Hence
the spectral excess above $\rho$ is at most that of the initial
graph, with positive part taken, plus $O(L^{-2})$. Both centres
have tree balls of radius $c\Delta L$ by suppression.

At the first centre persistence after \eqref{varygain} gives
a time at least $A_r L+c'\Psi(\Delta) L$ for small fixed $c'>0$,
since the persistence constant loses at worst a factor
$O(1/\Delta)$ and the remaining powers of $L$ are absorbed.
This proves the lower bound of part 1 by taking a subsequential
worst-time limit for each fixed $\Delta$.
For part 3 the untouched centre has time $A_r L+O(\log L)$.
Indeed use its full tree comparison on a sufficiently small
\emph{fixed} fraction of $L$. The sign tail and the constant
projection are then exponentially small in $L$, absorbing even
$(z/\rho)^t=e^{o(L)}$ under $R(p)$ alone as $\Delta\to0$.
The tree upper bound from Lemma~\ref{persist} costs a polynomial
factor by \eqref{levels}, and the same lemma gives the lower bound.
This proves separation.

\paragraph{Quantitative starting graphs.}
More generally suppose there is a fixed connected coloured
multigraph on $b$ vertices without half-loops, with
$\|P(p)-\Pi\|\le\rho$. Ordinary loops using a pair of reverse
ports are allowed. Take an independent uniform permutation of
$n$ sheets for each unoriented base edge, using the inverse in
reverse. On the new space (zero fibre sums) the matrix is a
self-adjoint linear polynomial in $db/2$ independent permutation
matrices restricted off constants, with coefficient dimension $b$.
Each oriented edge contributes its probability times the associated
base matrix unit tensored with its sheet permutation. The full
norm of the polynomial is one by compressing tests to their fibre
norms, with equality on trivial substitutions. Its reduced norm
is $\rho$, since assigning a different free generator to every
edge unfolds the base into a union of coloured trees. Indeed a
reduced closed path would have a nonempty reduced generator word.
The old space off constants satisfies the desired bound by hypothesis.

Theorem~3.9 of Chen, Garza-Vargas, Tropp and van Handel
\cite{cgtv}, with their Definition~3.1, applies since $db/2\ge2$.
With $N=bn$ and excess $L^{-2}$ it gives failure probability
$O_{p,b}(n^{-1} L^{16}\log L)=o(1)$. The simplicity and
tree-ball arguments of Section~5 work unchanged with the fixed
base types, since a compatible finite pattern has probability
$(1+O(1/n))n^{-e}$ and a partner is sampled in a fibre of size
$n$. Thus the preceding localization gives part 3 along these
orders.

With no self-inverse colours use a single vertex with ordinary
loops. For the remaining small-degree cases use that $\rho$ is at
least the sum of the weights on a pair of inverse colours or on
two self-inverse colours. Either pair gives a union of lines on
the tree, and a long interval tests the assertion. For one inverse
pair and one or two self-inverse colours, take two vertices,
put the pair on a loop at each, and run the other colours across.
Writing $a$ for the total pair weight, the old nonconstant norm
is $|2a-1|\le\max(a,1-a)\le\rho$. A single self-inverse weight
is bounded by $\rho$ by testing its edge.
For all colours self-inverse and $d=3,4$, sort the weights in
decreasing order and give the three perfect matchings of $K_4$
total weights $s_1=p_1,s_2=p_2,s_3=\sum_{j\ge3}p_j$, with
parallel edges if needed. The nonconstant eigenvalues are $2s_i-1$
by the three sign vectors constant on the pairs of the respective
matchings. Since every $s_i\le p_1+p_2$ and
$2s_i\ge 1-p_1-p_2$, their moduli are at most $p_1+p_2\le\rho$.
This proves the remaining assertions.
\end{proof}
\section{Comparison and remaining questions}

Lubetzky and Peres \cite{lp} give the Gaussian total variation
cutoff and the norm-dependent scales for simple walk on regular
Ramanujan graphs. Bordenave and Lacoin \cite[Theorem~1]{bl}
transfer a spectral condition at another weight to total variation
mixing at the entropy time. They ask about independence of
spectral conditions on p.~8. The earlier manuscript \cite{first}
answers those questions, derives the curve $\T_r$, and separates
optimal from strictly delayed mixing at fixed indices. The
energy method, marked words, tilted gain and fixed-index polynomial
comparison used here are developed there. We supplied the needed
proofs to make the present results independently checkable.

Chen and Saloff-Coste \cite{cs} give a general criterion for
maximum $L^r$ cutoff. Our examples have the gap that makes a
bounded change of threshold inexpensive. The question here is
where the times can be placed jointly. Hermon \cite{hermon}
exhibits sensitivity of uniform mixing to conductance changes.
Lemma~\ref{switch} concerns finitely many changed rows below two
under a strict comparison between two exponential rates.
Hermon, Sly and Sousi \cite{hss} prove cutoff with high probability
after adding a uniform perfect matching to a bounded degree graph
under a component-size condition. Baran, Hermon, \v Sarkovi\'c
and Sousi \cite{bhss} study the effect of varying its weight.
In Theorem~\ref{local} the changed rows can be adversarial,
with a quantitative spectral promise on the remaining reference
model. The radius bound is controlled by their number.
Paredes \cite{paredes} removes short cycles while retaining
spectral control. We insert prescribed cycles and certify the
inner quadratic form by its completed graph. A related online
construction \cite{davis} realizes continuous-time total variation
profiles at one prescribed vertex on regular expanders. Its
observable is a profile on a square-root window. Here we prescribe
many discrete times in different norms to bounded accuracy at
polynomially many vertices on one graph. Benjamini's bridge
observables \cite{benjamini} concern conditioned paths on transitive
Ramanujan graphs with logarithmic girth. Our starts need not be
related by any automorphism.

The new conclusions use the one-switch inequalities, separation
after the last visit to a fixed ball, and extraction and reimplantation
of a killed walk. The moving-index estimate additionally uses
cancellation in the affine recursion. The comparison concerns the sources listed below. It cannot establish
priority relative to unpublished work.

The scalar endpoint still requires a limiting optimization.
It would be interesting to compute it even for three self-inverse
colours. The cases of coincident auxiliary weights, the maximal
joint region of time vectors, and the crossover when
$\Psi(\Delta)L$ is small are unresolved here. Transitivity rules out
different times at different starts for any one invariant walk.
The possible vectors across exponents in that setting remain a
separate question.

\noindent\footnotesize
Mack Grenfell directed this research. OpenAI Codex developed and
wrote the arguments. This is a preprint without
independent referee or formal verification.

\begin{thebibliography}{12}
\small
\bibitem{bc} C. Bordenave and B. Collins.
\href{https://arxiv.org/abs/1801.00876}{Eigenvalues of random lifts
and polynomials of random permutation matrices}.
Annals of Mathematics 190 (2019), 811--875.
\bibitem{bl} C. Bordenave and H. Lacoin.
\href{https://arxiv.org/pdf/1812.06769v3}{Cutoff at the entropic time
for random walks on covered expander graphs}. JIMJ 21 (2022).
\bibitem{lp} E. Lubetzky and Y. Peres.
\href{https://arxiv.org/abs/1507.04725}{Cutoff on all Ramanujan graphs}.
GAFA 26 (2016).
\bibitem{cs} G.-Y. Chen and L. Saloff-Coste.
\href{https://doi.org/10.1214/EJP.v13-474}{The cutoff phenomenon for
ergodic Markov processes}. Electronic Journal of Probability 13
(2008), 26--78.
\bibitem{hermon} J. Hermon.
\href{https://arxiv.org/abs/1607.01672}{On sensitivity of uniform
mixing times}. 2016 preprint.
\bibitem{hss} J. Hermon, A. Sly and P. Sousi.
\href{https://arxiv.org/abs/2008.08564}{Universality of cutoff for
graphs with an added random matching}. 2020 preprint.
\bibitem{bhss} Z. Baran, J. Hermon, A. \v Sarkovi\'c and P. Sousi.
\href{https://arxiv.org/abs/2306.13077}{Phase transition for random
walks on graphs with added weighted random matching}. 2023 preprint.
\bibitem{paredes} P. Paredes.
\href{https://arxiv.org/abs/2002.07211}{Spectrum preserving short
cycle removal on regular graphs}. 2020 preprint.
\bibitem{cgtv} C.-F. Chen, J. Garza-Vargas, J. A. Tropp and
R. van Handel. \href{https://arxiv.org/pdf/2405.16026}{A new
approach to strong convergence}. Theorem~3.9 in the arXiv text.
\bibitem{davis} C. Davis and OpenAI Codex, Solved Conjectures.
\href{https://itsdavis.com/solved-conjectures/results/transitive-expander-cutoff/profile-realization/}{Which profiles can occur from a prescribed starting vertex?}
Online mathematical note, accessed 30 December 2026.
\bibitem{benjamini} I. Benjamini.
\href{https://arxiv.org/abs/2609.35213}{Very sharp distance and
range transitions for random walk bridges on Ramanujan graphs}.
2026 preprint.
\bibitem{first} M. Grenfell (direction) and OpenAI Codex.
\href{https://github.com/macklpgr/ramanujan-weights}{Ramanujan weights and mixing}. Preprint,
30 December 2026, Sections 2--8.
\end{thebibliography}
\end{document}